\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.05in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,graphicx,booktabs,microtype,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163952}
\definecolor{teal}{HTML}{00675B}
\definecolor{rust}{HTML}{983D21}
\hypersetup{pdftitle={How small can a flow sparsifier be?},pdfauthor={Joshua Nunley},
colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
\title{How small can a flow sparsifier be?}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
Which undirected networks can be replaced by small networks with the
same simultaneous routing possibilities? Fix a graph of allowed pairs of
terminals. If it has no three disjoint edges, a bounded number of vertices
suffices for exact preservation of fractional flows. Otherwise some
$n$-vertex inputs require $\Omega(n)$ vertices, even for simple unit-capacity
graphs of bounded pathwidth. The replacement may use arbitrary new edges
and real capacities. Planar inputs of maximum degree four can also force
unbounded order.

For $k$ terminals and relative error $\eps$ we construct one
replacement for all pairs. For fixed $k$ the logarithm of its order is
$O_k(\eps^{-(p-1)/2}\log(1/\eps))$ as $\eps\downarrow0$,
where $p=\binom{k}{2}$. We use a geometric coreset to select
terminal prices, retain a witness map for each price and couple
the resulting vertex distributions separately on every edge.
Already for three disjoint pairs some networks require
$\Omega(\eps^{-1/6}/\sqrt{\log(1/\eps)})$ vertices.
\end{abstract}

\section{Three disjoint pairs}

Suppose six sites use a network. If they communicate in two separate
triangles, we can keep every tradeoff between their rates in a network
of bounded size. If they communicate instead in three disjoint pairs, even
a network with a narrow path decomposition can require a linear number
of vertices to describe those tradeoffs exactly. The difference persists
when the replacement is designed from scratch.

Let $G$ be a finite undirected graph with nonnegative real capacities and
$k$ distinct labeled terminals $T$. Let $F$ be a simple graph on $T$.
For each edge of $F$ we may divide a nonnegative demand among paths
joining its ends. Other terminals may occur inside a path. All pairs and
both directions share each edge capacity. Write $\D_F(G)$ for the set
of simultaneously routable demands and $\D(G)$ for the all-pairs case.
An exact replacement $H$ has the same labels and the same region. More
generally a sparsifier of quality $q\ge1$ satisfies
\begin{equation}\label{eq:quality}
           \D_F(G)\subseteq\D_F(H)\subseteq q\D_F(G).
\end{equation}
Size means number of vertices, including terminals. There is no
restriction on the topology or capacities of $H$. A \emph{quotient} is
a special case obtained by partitioning the vertices with separate
terminal classes, summing capacities between classes and dropping loops.
A class need not be connected.

\begin{theorem}[Exact size]\label{th:exact}
Fix $F$. If the matching number of $F$ is at most two, every network
has an exact quotient of order bounded in terms of $F$ alone. Otherwise
the worst-case minimum order of an exact replacement on inputs of order
$n$ is $\Theta_F(n)$. The lower bound holds on simple unit-capacity graphs
of bounded pathwidth.
\end{theorem}

\begin{theorem}[Planar inputs]\label{th:planar}
For three disjoint pairs, planar graphs of maximum degree four with
positive integer edge capacities can require $\Omega(\log n)$ vertices
in every exact replacement, planar or otherwise. The logarithmic lower
bound also holds on simple unit-capacity planar inputs without the
degree restriction.
\end{theorem}

For $k\ge2$ and $0<\eps\le1$, put
\begin{gather}
 p=\binom{k}{2},\qquad L=1+\lfloor4k/\sqrt\eps\rfloor,\qquad B=pL^{p-1},
 \notag\\
 M=\lceil64k^3/\eps\rceil,\qquad A=\lceil512\,k^5M^k/\eps^2\rceil+2,\qquad
 \mathcal U(k,\eps)=k+(k-1)A^{kB}.
 \label{eq:order}
\end{gather}

\begin{theorem}[Approximation]\label{th:approx}
Every network with $k\ge2$ terminals has an all-pairs sparsifier of
quality $1+\eps$ and order at most $\mathcal U(k,\eps)$ for
$0<\eps\le1$. For rational capacities and rational $\eps$ it can be
constructed in time $f(k,\eps)$ times a polynomial in the input bit
length. For three disjoint pairs, the worst-case minimum order at this quality is
at least $\Omega(\eps^{-1/6}/\sqrt{\log(1/\eps)})$ as $\eps\downarrow0$.
This lower bound holds for integer capacities and pathwidth at most eleven.
\end{theorem}

In particular $\mathcal U(k,\eps)\le2^{(k/\eps)^{O(k^2)}}$. For
fixed $k$ its logarithm is $O_k(\eps^{-(p-1)/2}\log(1/\eps))$ as
$\eps\downarrow0$. At six terminals the exponent of $1/\eps$ in this
logarithmic estimate drops from $15$ in the first version~\cite{V1}
to $7$. Section~\ref{sec:scales} compares the two explicit upper
bounds. The optimal order for six terminals remains open.

Restricting a demand region to a smaller set of pairs amounts to setting
coordinates to zero. Thus the approximation lower bound holds for every
fixed $F$ on the linear side of Theorem~\ref{th:exact}. Extra labels
can be added as isolated terminals. On the bounded side even the
all-pairs problem on five terminals admits a constant-size exact quotient.

\subsection{What is known and what changes}

Krauthgamer and Mosenzon~\cite{KM} proved that six terminals can require
arbitrarily large exact replacements. Their Section~5 asks about planar
inputs, quantitative approximation and five terminals. Our exact lower
bound controls the order in terms of input size, with just three demand
coordinates. The positive side uses Karzanov's classification of finite
metrical spectra~\cite{Kar}. We give the short passage to one quotient
in Section~\ref{sec:dual}. Infinite spectrum by itself does not bound
the size of an arbitrary replacement from below. Large supply metrics
could still induce the same ratios on the demanded pairs.

Andoni, Gupta and Krauthgamer~\cite{AGK} gave approximate sketches in
general and sparsifier constructions for special graph classes. A sketch
can answer feasibility questions without providing an actual network.
Kournif's Lean proof~\cite{Kou} establishes existence of an approximate
network of bounded order for every fixed $k,\eps$. Its
\texttt{bounded\_representative} takes a finite maximum over networks
realizing certain records. We give an explicit order bound and a
construction with a running-time guarantee. The separation of scales
is related to that proof. Chen and Tan~\cite{CT} give a six-terminal
obstruction for partition-based constructions. Our use of a different
coupling on every edge permits more general replacements. For results
with small budgets of extra vertices see also~\cite{CTY}.

Our price selection adapts the extent coreset construction of
Chan~\cite[Theorem~2.6]{Chan}. The outer cube, the two mesh scales
and the exponent $(p-1)/2$ come from this geometric method. It builds
on work of Dudley~\cite{Dud} and Agarwal, Har-Peled and
Varadarajan~\cite{AHV}. See also Yu et al.~\cite{Yu} and the account
in~\cite[Section~2]{Survey}. The application here uses nonnegative
directions and normalizes each price by a single-pair flow. A retained
point comes with a map on the original network, which lets us install
the tests in a graph by the transport construction of~\cite{V1}.

For approximation, Krauthgamer and Mosenzon~\cite[Section~5]{KM}
report a polylogarithmic lower bound in $1/\eps$ at six terminals
and a bound of order $\widetilde\Omega(k\eps^{-1/6})$ for $k\ge10$.
We obtain polynomial growth already at six terminals. Our construction
uses their alternating-path idea. The new feature is a common price
assignment that makes it possible to recover many independent parameters
from three demand coordinates.

\lead{Outline.}
A facet normal records the exchange rates at one boundary point.
A graph of order $N$ can realize only normals of bounded arithmetic
complexity. In Section~\ref{sec:cells} a chain of cubes forces a
primitive coefficient exponential in the length of the chain.
Section~\ref{sec:planar} instead uses a tilted square grid on a sphere.
For approximation we first build a graph for a finite list of dual tests
in Section~\ref{sec:transport}, then remove the restriction on capacity
ratios in Section~\ref{sec:scales}. Section~\ref{sec:lines} proves the
lower bound by counting how many different demand regions can be
distinguished after rounding a replacement's capacities.

\section{What a terminal price can certify}\label{sec:dual}

Write $c_e$ for capacity. For nonnegative edge lengths $\ell$ let
$d_\ell$ be shortest-path distance. On a connected graph and for a
nonnegative demand vector $a$, fractional path packing gives
\begin{equation}\label{eq:dual}
 a\in\D_F(G)\quad\Longleftrightarrow\quad
 \sum_{ij\in F} a_{ij}d_\ell(i,j)\le\sum_e c_e\ell_e
                    \quad\text{for every }\ell\ge0.
\end{equation}
Indeed the set of edge loads from splittings of $a$ among simple paths is
compact and convex. Add the nonnegative orthant. If the capacity vector
lies outside the resulting closed convex set, a strictly separating
linear functional can be chosen with the smaller value at that vector.
Its coefficients must be nonnegative. Its minimum load cost is attained
by shortest paths. This proves~\eqref{eq:dual}. We may add edges of
capacity zero for connectivity. Conversely, when routing we may delete
all zero-capacity edges. A walk carrying flow may always be shortened
to a simple path by erasing cycles.

\subsection{Finitely many metrics give a bounded quotient}

A map $p$ of the vertices into a finite metric space $(X,\rho)$ gives
the valid inequality
\begin{equation}\label{eq:map}
 \sum_{ij\in F}a_{ij}\rho(p(i),p(j))\le
                      \sum_{uv\in E(G)}c_{uv}\rho(p(u),p(v)).
\end{equation}
This follows by summing triangle inequalities on routed paths. Suppose a
fixed finite list $\mathcal X$ of finite spaces suffices, meaning that
all these inequalities imply feasibility for any $G$.

For each space and each terminal assignment, keep a map of least right
side extending the assignment. Partition the vertices according to their
joint images under all retained maps, separating terminals further if
necessary. This gives at most
\[
                 k+\prod_{X\in\mathcal X}|X|^{|X|^k}
\]
classes. Every routing projects to the quotient. Each retained map
descends to the quotient with both sides of~\eqref{eq:map} unchanged.
The inequalities therefore give the reverse inclusion.

Here we use the finite part of Karzanov's metrical spectrum
classification~\cite[Sections 1 and 3]{Kar}. After isolated labels are
ignored, the cases with no three disjoint edges are exhausted as follows.
\begin{itemize}
\item On at most five sites cuts and the graph metric of $K_{2,3}$
suffice, by Theorem 1 there and the cut result on fewer sites.
\item For the union of two stars cuts suffice. For a triangle and a star
one may use cuts and $K_{2,3}$, by (1.2) and (3.1) there.
\item For two disjoint triangles the finite spectrum argument following
(20) there uses the metric of a fixed graph on sixteen vertices.
\end{itemize}
To see why the packing statements suffice, for each length assignment
one takes a nonnegative combination of pulled-back metrics dominated by
the lengths on edges and equal in sum to the shortest distances on the
allowed terminal pairs. Summing~\eqref{eq:map} gives~\eqref{eq:dual}.
Where cyclic evenness is required, scale rational lengths to even integers
and divide back. Real lengths follow by continuity of shortest distances
on a fixed finite graph. This proves the bounded side of
Theorem~\ref{th:exact}.

\subsection{A bound independent of capacity precision}

Consider three prescribed pairs $(s_i,t_i)$, $1\le i\le3$. A price is
\emph{tight} at a feasible $u$ when equality holds
in~\eqref{eq:dual}. If capacities were defined as the loads of a
specified routing of $u$, tightness is equivalent to every positive
path of that routing being shortest. We will use this observation in
both lower bounds for exact replacement.

\begin{lemma}[Primitive coefficients]\label{lem:normal}
Suppose $u$ has three positive coordinates and the triples of terminal
distances at tight prices form the ray spanned by a primitive
nonnegative integer vector $v\ne0$. Then $u$ lies in the relative
interior of a facet. Every exact replacement of order $N$ satisfies
$\norm v\le 2^{3N}$.
\end{lemma}
\begin{proof}
On any network of order $N$ realizing the region use three nonnegative
scalar potentials $p_i$ with $p_i(s_i)=0$. The inequalities with
coefficients $p_i(t_i)$ and edge lengths
$\ell_{xy}=\max_i|p_i(x)-p_i(y)|$ suffice. Indeed, from any lengths
one can take distances from $s_i$ as the potentials, preserving the
coefficients and only decreasing cost. Conversely path inequalities
give validity. At a tight potential each coefficient must equal the
corresponding shortest distance under its induced lengths, since all
$u_i$ are positive.

Specify one maximizing signed increment at every edge. These choices
cover the potential space by finitely many polyhedral cones on which
both sides are linear. Nonnegativity makes each cone pointed, so
its extreme rays suffice. The defining rows in $3N$ variables are
integral of Euclidean norm at most two, dividing a comparison between
opposite increments of one potential by two. For an extreme ray take
$3N-1$ independent active rows. The vector of signed maximal minors
spans the ray up to orientation. By Hadamard's inequality each entry
is at most $2^{3N-1}$ in absolute value.

The region contains the box $[0,u]$. Its normal cone at $u$ is
generated by the active test normals in this finite description,
since nonnegativity is inactive. On the input these normals lie on
the stipulated ray, and a nonzero support exists there. Hence the
normal cone is precisely that ray, proving the facet assertion.
On any replacement the cone is the same. At least one active integer
normal is nonzero and is a positive integer multiple of $v$ by
primitivity. Applying the minor bound on the replacement proves the
claim.
\end{proof}

\section{A linear obstruction with three pairs}\label{sec:cells}

We build a network from a set of points in $\R^3$. The three coordinates
will be distance potentials for the three pairs. Shortest paths force
the positions to be rigid up to a common scale and translation. The
choice of the last few paths then fixes the center and forces a
prescribed ratio at the terminals.

\begin{proposition}\label{prop:cells}
For every integer $l\ge1$ there is a network of order and total positive
integer capacity $O(l)$ on three disjoint terminal pairs with a facet
of primitive normal
\[
                  (2^{l+1},\,2^{l+1},\,2^{l+1}-1).
\]
The graph has bounded pathwidth.
\end{proposition}

\subsection{A rigid set of sites}

Put $t=2-2^{-l}$ and $r=(2,2,t)$. We need $O(l)$ sites $X$ and $O(l)$
distinguished steps between them. Each step has equal absolute increments
in all three coordinates. We require three further properties.
\begin{enumerate}
\item If $p:X\to\R^3$ has $p(y)-p(x)$ a nonnegative multiple of $y-x$
on every step, then $p(x)=cx+b$ everywhere for one $c\ge0$ and $b\in\R^3$.
\item For all $x\in X$ and distinct $i,j$,
$|x_i|+|x_j|\le\min(r_i,r_j)$.
\item For each $(i,j)\in\{(1,2),(2,1),(3,1)\}$ and each
$\sigma,\tau\in\{-1,1\}$ some site satisfies $\sigma x_i+\tau x_j=r_i$.
\end{enumerate}

Use the linear transformation
\[
           x=Az,\qquad
           A=\frac12\begin{pmatrix}
            1&1&-1\\ 1&-1&1\\ 1&-1&-1
           \end{pmatrix}.
\]
A cell consists of the images of the eight corners of an axis-parallel
cube, with its twelve edges and the body diagonal joining the least
and greatest corners. These steps have the required equal absolute
increments, since the three columns and their sum do. Along each
increasing three-edge path between the ends of the diagonal, the
displacements must add up to the displacement on the diagonal.
Independence of the columns forces each multiplier to equal the diagonal
multiplier. Every edge occurs on such a path, so property 1 holds on
each cell. Two rigid sets sharing two distinct points must have the
same scale and translation.

Start with the image of the unit cube $[0,1]^3$. Add a single
point $a=(1,1,0)=A(2,1,1)$, with steps to the two corners
$(1/2,1/2,\pm1/2)$. Both steps have equal absolute coordinate
increments. Once the cube is placed, the two nonparallel lines from
its corners in these directions force $p(a)=ca+b$, even when $c=0$.
This gives the contact at $z_1=2$. To reach $z_2=t$, add at stage $s=1,\ldots,l$ the two cubes of side $h=2^{-s}$ given by
\[
 [ih,(i+1)h]\times[2-2h,2-h]\times[0,h],\qquad i=0,1 .
\]
They share a face. Their union contains $(0,2-2h,0)$ and
$(2h,2-2h,0)$, two distinct vertices of the preceding stage or of
the base when $s=1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.45cm,y=1.93cm,every node/.style={font=\small}]
\draw[->,gray] (-.04,0)--(2.22,0) node[right] {$z_1$};
\draw[->,gray] (0,-.04)--(0,2.2) node[above] {$z_2$};
\draw[ink,fill=ink!5] (0,0) rectangle (1,1);
\node[ink] at (.5,.45) {base};
\draw[rust,thick] (1,0)--(2,1)--(1,1);
\fill[rust] (2,1) circle (1.8pt) node[right] {$a$};
\foreach \h in {.5,.25,.125,.0625}{
\foreach \i in {0,1}{
\draw[teal,fill=teal!9] (\i*\h,2-2*\h) rectangle ++(\h,\h);}
\foreach \i in {0,2}{\fill[teal] (\i*\h,2-2*\h) circle (1.8pt);}}
\foreach \i in {0,1}{\fill[rust] (1,\i) circle (1.8pt);}
\draw[teal,->] (1.37,1.69) node[right,align=left]{two shared corners\\at each stage} --(.54,1.69)--(.5,1.51);
\node[below] at (1,0) {$1$};
\node[below] at (2,0) {$2$};
\node[left] at (0,1) {$1$};
\node[left] at (0,2) {$2$};
\end{tikzpicture}
\caption{Projection of the cubes before applying $A$, for $l=4$.
The two links to the right force the extra point $a$.
Each pair above
the base has $z_3\in[0,h]$. Dots mark attachment points.}
\label{fig:cubes}
\end{figure}

Take four copies $(\sigma x_1,\tau x_2,\tau x_3)$ with independent
signs $\sigma,\tau$, identifying coincident sites. The transformed
base contains $0,e_1,e_2$. Changing the first sign leaves zero and
a signed $e_2$ in common. Changing the second leaves zero and a
signed $e_1$. This proves property 1 for the union. The three sums
of absolute coordinates of $Az$, in order $12,13,23$, are
\[
 \max(|z_1|,|z_2-z_3|),\quad
 \max(|z_2|,|z_1-z_3|),\quad
 \max(|z_3|,|z_1-z_2|).
\]
In the base they are at most one. At the additional point they
are $2,1,1$, respectively. At every subsequent stage
all $z$ coordinates belong to $[0,t]$. This proves property 2.
The levels $z_1=2$ and $z_2=t$ give equality for the first and second
sums respectively. The sign copies give every contact in property 3.

\subsection{Turning steps into shortest paths}

Create one vertex per site, and six additional terminals $T_i^\sigma$
at positions $\sigma r_i e_i$ for $i\in\{1,2,3\}$ and
$\sigma\in\{-1,1\}$. The pairs are $T_i^-T_i^+$. Join each terminal
to each site and include the steps. Price each edge by the maximum
norm of the difference of its positions. By property 2,
\[
             \ell(T_i^\sigma,x)=r_i-\sigma x_i .
\]
Triangle inequalities show that the three distances are $2r_i$,
attained via any site. Send one unit on each of the following paths,
using their total loads as capacities.
\begin{enumerate}
\item For every $i$ and site $x$ take $T_i^-,x,T_i^+$.
\item For every step and each $i$, order its ends $x,y$ so that
$x_i<y_i$ and take $T_i^-,x,y,T_i^+$. The step costs $y_i-x_i$.
\item For each ordered pair $(i,j)$ in property 3 and each sign
$\sigma$, take sites $v_\tau$ with
$\sigma(v_\tau)_i+\tau(v_\tau)_j=r_i$ for $\tau=\pm1$. Take the path
\[
                T_j^-,v_-,T_i^\sigma,v_+,T_j^+ .
\]
Each half costs $r_j$ by the contact equality.
\end{enumerate}
For the specified contacts the two sites can be taken distinct.
Indeed the contact for the first sum may use $z=(2,1,1)$,
and that for the second may use $z=(0,t,0)$, followed by sign
changes. All paths are shortest. Consequently the delivered positive
vector $u$ has a nonzero tight price.

Take any other tight price $\ell'$ with distances $2R_i$. Every path
above remains shortest. The first paths give numbers $p_i(x)$ such that
$\ell'(T_i^\sigma,x)=R_i-\sigma p_i(x)$. The second give
$p_i(y)-p_i(x)=\ell'(xy)$ in their chosen orientations. Since the
same price occurs in all three equations, property 1 gives $p(x)=cx+b$.
The third paths now cost
\[
                 2R_j+2R_i-2cr_i-2\sigma b_i=2R_j .
\]
Using both signs yields $b_i=0$ and $R_i=cr_i$ for every $i$.
Lemma~\ref{lem:normal} gives the stated primitive normal and forces
$N\ge(l+1)/3$ in every exact replacement.

\lead{Size and pathwidth.}
There are at most $4(1+2l)$ cells, each with eight sites and thirteen
steps, and four additional sites with two steps each. The paths have at most four edges and their number is
$O(l)$, proving the bound on total capacity. For a path decomposition
keep the six terminals and all initial sites in every bag, and sweep
the stages two at a time, keeping all sign copies of the two stages.
At stage $s$ the value $|x_1|+|x_3|$ equals $z_2$ and lies in
$[2-2^{1-s},2-2^{-s}]$. Nonadjacent stages have disjoint intervals.
Thus the bags containing each site form an interval even after
identifications, and bag size is bounded. This proves
Proposition~\ref{prop:cells}.

Replace each edge of integer capacity $c$ by $c$ two-edge unit paths,
each with its own new middle vertex. Splitting and recombining path
weights preserves the region. Insert one bag per middle vertex next
to a bag containing the old ends, copying that bag and adding only the
new vertex. This preserves bounded pathwidth and gives a simple
unit-capacity graph of order $O(l)$. For any sufficiently large $n$
choose $l$ proportional to $n$ with enough room to pad the graph by
isolated vertices and add any further terminal labels. Restricting to
a matching proves the lower bound for general $F$. Keeping the input
itself gives the upper bound in Theorem~\ref{th:exact}.

\section{A planar obstruction}\label{sec:planar}

Here we force the primitive normal $(m,m-1,m-1)$ with $O(m^2)$
vertices. The construction uses the two ways to cross a square
between opposite corners. If the two ways tie for both diagonals,
opposite edges have equal prices. A tilt in the grid identification
propagates these equalities by two steps at a time.

\subsection{The graph and its three distances}

Let $m\ge5$ be odd, let $a=(m,1)$, $b=(-1,m)$ and put
$\Lambda=\Z a+\Z b$. Take the square grid modulo translations by
$2\Lambda$ and inversion $x\mapsto-x$. Denote a vertex by $[x]$.
The intermediate torus has $4(m^2+1)$ vertices, four fixed by
inversion, represented by $0,a,b,a+b$. The final graph has
$2(m^2+1)+2$ vertices and maximum degree four.

To see planarity use coordinates in the basis $a,b$. The surface
quotient has representatives in the cylinder
$[0,1]\times(\R/2\Z)$, identifying $y$ with $-y$ on each end circle.
This glues the two rectangles with second coordinate in $[0,1]$ and
$[-1,0]$ along their entire boundaries by reflection. The result is a
sphere. The fixed points are grid vertices, so the edge interiors
introduce no crossings. Merge parallel edges. With unit lengths,
\begin{equation}\label{eq:lift}
 d([x],[y])=\min_{\sigma=\pm1,\ z\in2\Lambda}
                         \lVert x-\sigma y-z\rVert_1 .
\end{equation}
Every grid path projects, and each step of a quotient path lifts
from any current representative by a grid symmetry.

The following are the three terminal pairs and their distances.
\begin{center}
\begin{tabular}{cccc}
\toprule
Pair & First site & Second site & Distance\\
\midrule
1 & $[0]$ & $[a+b]$ & $2m$\\
2 & $[(m-1,0)]$ & $[(0,m-1)]$ & $2m-2$\\
3 & $[(m+1,0)]$ & $[(0,m+1)]$ & $2m-2$\\
\bottomrule
\end{tabular}
\end{center}
The shortest nonzero axis vector of $\Lambda$ has length $m^2+1$.
Thus the four axis sites are nonfixed and distinct on each axis.
A coincidence across axes would require a nonzero vector in $2\Lambda$
of Euclidean norm at most $\sqrt2(m+1)<2\sqrt{m^2+1}$.

For pair 1 the displacement in~\eqref{eq:lift} has odd coefficients
on $a,b$. Absolute coefficients one give length $2m$ and the other
choices have Euclidean length greater than $2m$. For $u=m\pm1$ a
quarter turn preserves the lattice, so for the axis pairs it suffices
to bound $\lVert(u,u)-2pa-2qb\rVert_1$ for integers $p,q$.
A length below $2m-2$ would imply
\[
 2\sqrt{m^2+1}\sqrt{p^2+q^2}
 <\sqrt2(m+1)+2m-2<4\sqrt{m^2+1},
\]
so $p,q\in\{-1,0,1\}$. If $p\ne q$, half the absolute difference
of the displacement coordinates is $|p(m-1)-q(m+1)|\ge m-1$.
If $p=q$, half their absolute sum is $|u-2pm|\ge m-1$.
These rule out a shorter path. The paths below attain all three
distances.

\subsection{Which walks have to remain shortest?}

For each row of the following table use monotone paths in the indicated
rectangle. The sign records whether the coordinates change in the same
or opposite directions.
\begin{equation}\label{eq:rect}
\begin{array}{c|rrc}
\text{Pair}&\text{Start}&\text{End}&\text{Sign}\\ \hline
 1&(0,0)&(m-1,m+1)&+\\
 1&(0,0)&(-m-1,m-1)&-\\
 2&(m-1,0)&(0,m-1)&-\\
 2&(-m+1,0)&(0,m-1)&+\\
 3&(m-1,2)&(2m-2,m+1)&+
\end{array}
\end{equation}
In the last row the start is $2a-(m+1,0)$ and the end is
$2(a+b)-(0,m+1)$. The ends of the first two rows are $a+b$ and
$b-a$. All these paths project to geodesics.

In each rectangle take one monotone path traversing each full row
and one traversing each full column, reaching and leaving it along the
sides. Thus all directed steps from start toward end are covered by
$w+h+2$ paths for width $w$ and height $h$. Include the quarter-turn
images of these paths through all four rotations, with multiplicity.
Indeed $R(x,y)=(-y,x)$ sends $a,b$ to $b,-a$ and takes each terminal
pair to itself as an unordered pair. Give every selected path one unit
of flow and each edge the sum of its loads. Remove unused edges,
retaining all vertices. Total capacity is $O(m^2)$. The all-ones
lengths are tight at the resulting positive demand.

\subsection{Propagation of prices}

Let $d_1,d_2,d_3$ now be the distances for arbitrary tight prices.
Lift prices to the grid on the retained edges. Along every directed
step in a listed rectangle the distance from its starting terminal
increases by that step's price, since a chosen shortest path uses it.
Consequently every monotone path across the rectangle remains shortest.
On a square covered with both signs, cyclic prices $A,B,C,D$ satisfy
$A+B=C+D$ and $A+D=B+C$. Hence $A=C$ and $B=D$.

Every square of the strip
\[
                    [-m-1,m-1]\times[0,m-1]
\]
has both signs. On the right use rows one and three of~\eqref{eq:rect}.
On the left the second row supplies the negative sign. The fourth
supplies the positive sign from $-m+1$ to zero and the last row,
translated by $-2a$, supplies it from $-m-1$ to $-2$.

Write $v_y$ for the price from $(m-1,y)$ to $(m-1,y+1)$,
$0\le y\le m$. For $0\le y\le m-2$ it agrees with the price at
the same height all the way across to $x=-m-1$. Translating that
edge by $2a$ gives
\[
                       v_y=v_{y+2}\quad(0\le y\le m-2).
\]
Let $H$ be the price from $(0,0)$ to $(m-1,0)$ along the axis.
Following the bottom and right sides of the first rectangle and
the bottom and left sides of the third gives
\[
 d_1=H+\sum_{y=0}^m v_y,\qquad
 d_2=H+\sum_{y=0}^{m-2}v_y,\qquad P:=d_1-d_2=v_0+v_1 .
\]
Apply the same argument to the rotated prices $\ell(R\cdot)$.
The three distances are unchanged, so their period sum is again $P$.
On $x=0$ the first $m-1$ vertical steps have that same alternating
pattern for the rotated prices. They map to the horizontal segment
of price $H$ by rotation and inversion. Thus $H=(m-1)P/2$,
$d_1=mP$ and $d_2=(m-1)P$.

In the last rectangle go first up to $a+b=(m-1,m+1)$, then right.
The first part costs $\sum_{y=2}^m v_y=(m-1)P/2$. Rotating this first
part gives a shortest path with the same endpoints as the second part,
in reverse order. Indeed $[R(a+b)]=[a+b]$ and
$R(2a-(m+1,0))=2b-(0,m+1)$ represents $[(0,m+1)]$.
Its cost in the original
prices equals the first part's cost in rotated prices, again
$(m-1)P/2$. This proves $d_3=(m-1)P$. Unit prices give $P=2$, so
Lemma~\ref{lem:normal} yields $N\ge(\log_2 m)/3$.
The unit-path substitution of Section~\ref{sec:cells} can be drawn in
thin neighborhoods of the old edges. Its order remains $O(m^2)$.
This proves Theorem~\ref{th:planar}.

\section{An explicit approximate replacement}\label{sec:transport}

We use the parameters of~\eqref{eq:order} throughout the recursion.
The transport step and the scale splits keep the error
parameter $\eta$ of~\cite{V1}. We allow a larger relative loss
$\theta$ in selecting the price tests. Set
\begin{equation}
 \eta=\frac{\eps}{16k},\qquad \theta=\frac{\eps}{4},\qquad R=M^k .
 \label{eq:params}
\end{equation}
Thus $M=\lceil4k^2/\eta\rceil$ and $A=\lceil2k^3R/\eta^2\rceil+2$.
First consider a connected positive-capacity graph with $2\le t\le k$
terminals in which the maximum single-pair flow values $\lambda_{ij}$
all lie in $[1,R]$. Section~\ref{sec:scales} reduces general inputs to
such graphs. The key is to put a probability distribution on grid points
at each vertex. For a particular edge we may choose how to couple the
two distributions. We need no common random partition of the graph.

\subsection{Coupling nearby points without an additive loss}

\begin{lemma}\label{lem:grid}
For $0<\delta\le\tau\le1$ and $x\in[0,1]^d$, let $\mu_x$ be the law
of a uniform point in $x+[0,\tau)^d$ rounded down to multiples of
$\delta$ in each coordinate. The support is within maximum distance
$\tau$ of $x$. For $x,y$ there is a coupling $(X,Y)$ with
\[
              \E\norm{X-Y}\le(1+d\delta/\tau)\norm{x-y}.
\]
\end{lemma}
\begin{proof}
The support assertion follows from $\delta\le\tau$. Set $v=y-x$,
$A=x+[0,\tau)^d$, $B=A+v$. If $v=0$ couple identically. Otherwise,
before rounding, fix $A\cap B$ pointwise. For $z\in A\setminus B$
keep adding $v$ until first leaving $A$, landing in $B\setminus A$.
The inverse on $B\setminus A$ subtracts $v$ until first leaving $B$.
Indeed along a progression of step $v$ the indices lying in $A$ form
a finite interval of integers. This is a measure-preserving bijection
by translation on finitely many measurable pieces.

The displacement is $mv$ for a nonnegative integer $m$. Comparing
the means gives $\E m=1$. A union bound on the boundary strips gives
$\Pr(m>0)\le d\norm v/\tau$. Rounding leaves equal points equal and
increases every other distance by at most $\delta$. The two bounds
give the result.
\end{proof}

An additive error per edge would be multiplied by the sum of all
capacities. This sum can be arbitrarily large at fixed terminal
connectivities. The coupling instead charges the rounding error to the
original length of each edge.

\subsection{A finite family of price tests}

Index the $m=\binom t2$ pairs by $e$. For a nonnegative demand $a$
the least congestion $\gamma$ is the smallest $s$ such that
$a\in s\D(G)$. By~\eqref{eq:dual},
\begin{equation}\label{eq:maxprice}
 \gamma=\max_{\ell\ge0,\;\sum_f c_f\ell_f\le1}
                   \sum_{i<j}a_{ij}d_\ell(i,j).
\end{equation}
We omit zero-capacity edges, so the set of lengths is compact. Define
$\omega_e=a_e/\lambda_e$ and $Y_e=\lambda_e d_\ell(i,j)$
for $e=\{i,j\}$. A maximum single-pair flow and the capacity budget
give $0\le Y_e\le1$. Restricting to that pair gives $0\le \omega_e\le\gamma$.
Thus $\gamma=\max_Y \omega\cdot Y$ on a subset of $[0,1]^m$.

\lead{Feasible lower prices.}
Set $\Delta=\theta/(2m)$. Enumerate vectors $x$ with coordinates in
$\{0,\Delta,\ldots,\lfloor1/\Delta\rfloor\Delta\}$ and keep those dominated by
some $Y$ in every coordinate. The resulting set $X$ contains zero.
A vector is kept exactly when there is a map $f^x:V(G)\to[0,1]^t$
satisfying
\begin{equation}\label{eq:tests}
 f^x_i(i)=0,\qquad f^x_i(j)\ge x_{ij}/\lambda_{ij}\ (i<j),\qquad
 \sum_{vw}c_{vw}\norm{f^x(v)-f^x(w)}\le1 .
\end{equation}
Indeed, for a dominating $Y$ take the coordinates
$v\mapsto\min(1,d_\ell(i,v))$, using $\lambda_{ij}\ge1$.
Conversely, assigning each edge the maximum coordinate difference
gives admissible lengths, and the triangle inequality gives the target
distances. One auxiliary variable per edge dominating all signed
differences makes~\eqref{eq:tests} a linear feasibility problem.
Save one witness map for each feasible $x$. Rounding a maximizing $Y$
down gives $x\in X$ with
\[
                  \omega\cdot(Y-x)\le m\Delta\gamma=\theta\gamma/2.
\]

\lead{Selecting the maps.}
Following Chan's outer-cube construction~\cite[Theorem~2.6]{Chan},
put $D=\lceil\sqrt{m/\theta}\rceil$. On each face of $[0,2]^m$
with one coordinate equal to two, let the other coordinates range over
$0,1/D,\ldots,2$. For every resulting grid point $c$ select
a nearest vector $y_c\in X$ in Euclidean distance. Keep only the
witness maps of the selected vectors. All choices precede the demand.

\begin{lemma}\label{lem:faces}
At most $B$ maps are selected. For every demand some selected $y_c$
satisfies $\omega\cdot y_c\ge(1-\theta)\gamma$.
\end{lemma}
\begin{proof}
There are $m(2D+1)^{m-1}$ indexed points, possibly with repetitions.
Since $4m\le2k(k-1)\le(2k-1)^2$,
\[
    D < (2k-1)/\sqrt\eps + 1 \le 2k/\sqrt\eps .
\]
Thus $2D+1\le L$ and $m\le p$ gives the count.

If $\omega=0$ any choice works. Otherwise let $x$ be the rounded maximizer
and set
\[
       s=\max_e\frac{\omega_e}{2-x_e},\qquad z=x+\omega/s .
\]
Then $0<s\le\gamma$, and $z$ lies on one of the specified faces.
Round its free coordinates down to obtain $c$ with
$\lVert z-c\rVert_2^2\le m/D^2$. For $y=y_c$, completing the square gives
\begin{align*}
 2(z-x)\cdot(x-y)
 &=\lVert y-c\rVert_2^2-\lVert x-c\rVert_2^2
   +\lVert z-c\rVert_2^2-\lVert y-x+z-c\rVert_2^2\\
 &\le \lVert z-c\rVert_2^2 .
\end{align*}
Multiplying by $s/2$ bounds $\omega\cdot(x-y)$ by $\theta\gamma/2$.
Adding the rounding loss proves the claim.
\end{proof}

\lead{Example.}
For a triangle of unit edges at $\eps=1$, each $\lambda_e=2$.
The feasible lower prices in the unit cube are precisely those
with coordinate sum at most two. Indeed each distance is at most
its edge length. Conversely increase the coordinates to sum two,
keeping each at most one. Dividing by two gives a pseudometric
of cost one on the triangle. Here $m=3$, $\Delta=1/24$ and $D=4$.
Thus $3\cdot9^2=243$ queries suffice, with repetitions allowed.

\subsection{Installing capacities}

Use
\[
              \tau=\frac{\eta}{k^2R},\qquad
              \delta=\frac{\eta\tau}{k}.
\]
Make a grid in $[0,2]^t$ of spacing $\delta$ for each selected test.
The replacement has all points of the product grid as vertices,
together with $t$ distinct terminal vertices. The number of grid
vertices is at most $(\lceil 2/\delta\rceil+2)^{kB}=A^{kB}$.

At every old vertex $u$ take the product law $\mu_u$ of the rounded
cubes from Lemma~\ref{lem:grid} at the block positions $f^y(u)$.
For each edge $uv$ fix an orientation for bookkeeping and choose
a coupling $\pi_{uv}$ of $\mu_u,\mu_v$ by multiplying the block
couplings from that lemma. In each block $y$ the expected displacement
is at most $(1+\eta)\norm{f^y(u)-f^y(v)}$. Add undirected capacity
$c_{uv}\pi_{uv}(z,w)$ between grid vertices $z,w$ for every ordered
entry. Drop loops and sum parallel capacities. Join actual terminal
$i$ to grid vertex $z$ with capacity $kR\mu_i(z)$. Call this graph $H$.

\begin{lemma}\label{lem:regular}
The graph satisfies
$\D(G)\subseteq\D(H)\subseteq\frac{1+2\eta}{1-\theta}\D(G)$.
\end{lemma}
\begin{proof}
Take an old path from $i$ to $j$. Sample the first grid point from
$\mu_i$. At each edge use its coupling conditioned on the current
point, transposing the coupling for reverse traversal. The marginal
at every visited vertex $u$ is $\mu_u$ by induction. Split the path
weight according to this finite law of walks. Both traversal directions
therefore charge the same installed entry its probability times the
corresponding old load. Summing the two directions respects its capacity.
Only the ends of the path need terminal edges. The weight of all paths
ending or starting at $i$ is at most
$\sum_{j\ne i}\lambda_{ij}\le kR$, so those edges suffice as well.
Visits to other terminals use only grid points. Discard zero moves
and erase cycles to give the first inclusion.

Conversely fix a block $y$ and price edges by maximum distance in this
block, using $f^y(i)$ for the position of each actual terminal. By the
coupling estimate and~\eqref{eq:tests}, grid edges cost in total at most
$1+\eta$. Terminal edges cost at most $tkR\tau\le\eta$. Every path
between $i$ and $j$ costs at least $y_{ij}/\lambda_{ij}$.
Thus $\omega\cdot y\le1+2\eta$ for every selected $y$ and $a\in\D(H)$.
By Lemma~\ref{lem:faces}, $(1-\theta)\gamma\le1+2\eta$.
\end{proof}

The probabilities here are deterministic capacity specifications.
For rational inputs the grid laws are products of rational interval
lengths divided by the appropriate volumes. To find a block coupling
solve a transportation linear program with those marginals and grid
distance as objective. Lemma~\ref{lem:grid} certifies the optimum is
small enough. This avoids iterating a potentially very small translation
in the proof of that lemma.

\section{Removing the dependence on capacity ratios}\label{sec:scales}

The pairwise flow values in a connected component with $t$ terminals
take at most $t-1$ distinct values. At any threshold, having connectivity
at least that threshold, with equality of the two sites also allowed,
is an equivalence relation by the minimum-cut characterization.
As the threshold decreases through each distinct value, classes merge.

If no consecutive values have ratio at least $M$ from~\eqref{eq:order},
divide capacities by the smallest value. The largest new value is at
most $M^k=R$, so we can apply Section~\ref{sec:transport} and rescale.
We handle a large gap by splitting off several groups at once. The
point requiring care is that different copies of the original edges
will appear in the pieces.

\begin{lemma}[Separation at a gap]\label{lem:gap}
Let $a<b$ be consecutive connectivity values, with $b/a\ge M$.
Group terminals at threshold $b$. If there are $g$ groups put
$s=(g-1)a$. There is a network $Q$ obtained by joining smaller
terminal problems at terminals, with
\begin{align*}
 \D(G)&\subseteq\alpha\D(Q),& \alpha&=1+\frac{3s}{b-s},\\
 \D(Q)&\subseteq\beta\D(G),& \beta&=1+\frac{2ks}{b}.
\end{align*}
The pieces have respectively $g$ terminals and $|C|$ terminals for each
nonsingleton group $C$.
\end{lemma}
\begin{proof}
Here $2\le g<t$ and $s<b$. Choose at most $g-1$ cuts of capacity at
most $a$ separating the groups. While two groups remain
undistinguished, take a minimum cut for one terminal from each. No
such cut splits a group. Each cut strictly refines the partition into
classes distinguished so far. Let $J$ be the union of their edge
sets. It has capacity at most $s$.

After deleting $J$, the terminals in one nonsingleton group $C$
have pairwise connectivity at least $b-s$, by the cut bound. Take
their component $G_C$. These components for different groups are
disjoint. For a singleton take just its terminal. In a fresh copy
of the entire original graph identify all terminals within each
group, obtaining $G_0$. Every path between different group terminals
crosses one of the chosen cuts, so the total demand routable on $G_0$
is at most $s$. Form $Q$ by joining each $G_C$ to $G_0$ only at one
chosen terminal in $C$, the anchor representing that group in $G_0$.

\lead{From the original graph to the pieces.}
Project intergroup paths to $G_0$. Keep each intragroup path avoiding
$J$ in its own $G_C$. The lost intragroup paths have total weight at
most $s$. Also join each end of every intergroup request to its own
anchor. These new requests and the lost ones together have volume at
most $3s$. Each can use a suitable fraction of a single-pair flow of
value $b-s$ inside its group. Superposition adds at most $3s/(b-s)$
times the capacity of each edge. Concatenation proves the first inclusion.

\lead{From the pieces to the original graph.}
Take a feasible demand on $Q$. Simple paths for pairs in $C$ stay in
$G_C$ because there is just one attachment. Intergroup paths give
a feasible demand between group terminals in $G_0$ by restriction.
Fix any prices on the original graph of total capacity-weighted cost
one. Regard edges as intervals of the assigned lengths, identifying
zero distances. Split the lengths into the part inside the union of
closed balls of radius $1/b$ around all terminals and the part outside.
This requires finitely many subdivisions since the distance on an
edge is the lesser of the two lengths via its endpoints. Write $A$
for the capacity-weighted inner cost.

For a pair in one group, its original distance is at most $1/b$.
On every path between them the inner lengths alone cost at least the
original distance. A path staying inside pays its full length, and a
path leaving has already paid at least $1/b$ inside the first ball.
The contribution to~\eqref{eq:dual} from these pairs is therefore at
most $A$, since the $G_C$ are disjoint subgraphs of the original.

For two different groups, the distance between any prescribed terminals
of the groups in $G$ is at most the distance on $G_0$ under outer
lengths plus $2k/b$. Here parallel edges of $G_0$ retain their original
identities when assigned outer lengths. Shrink each connected component of
the union of balls to one point. Each group is in one such component.
A component of $j$ balls has intrinsic diameter at most $2j/b$,
by a simple chain of intersecting balls and shortest paths through
their centers. Every walk of $G_0$ projects to the shrunk space at
most at its outer cost. A shortest path there visits each shrunk
component at most once. Restore these visits, including the end
components, at total extra cost at most $2k/b$.

The intergroup contribution is thus at most $1-A+2ks/b$, using the
routing in $G_0$ and its volume bound. Adding proves the second
inclusion by~\eqref{eq:dual} and homogeneity. A zero total cost on
a connected positive-capacity graph gives only zero distances.
\end{proof}

\subsection{Recursion, order and bit complexity}

When networks meet only at designated terminals, replacing each piece
with quality at most $q$ preserves the same quality for the union
\cite[Lemma 5.2]{AGK}. Split a path wherever it switches pieces,
reroute the resulting demands within each piece and concatenate.
For each pair of attachment sites distribute its new paths among
the original requests proportionally. This works in either direction
with the appropriate scaling.

Replace the pieces in Lemma~\ref{lem:gap} recursively, attach at the
same anchors and multiply all resulting capacities by $\alpha$.
The first inclusion then holds without loss. The quality is at most
$\alpha\beta$ times the largest child quality. Since $s\le ka$,
\[
 \alpha\le 1+\frac{3k}{M-k}\le 1+\eta,\qquad
 \beta\le 1+\frac{2k^2}{M}\le 1+\eta .
\]
All child problems have fewer terminals. The depth is at most $k-1$,
so the final quality is at most
\[
 \frac{(1+2\eta)(1+\eta)^{2(k-1)}}{1-\theta}
 \le \frac{(1+\eta)^{2k}}{1-\eps/4}
 \le \frac{1+\eps/2}{1-\eps/4}\le 1+\eps.
\]
Indeed $(1-2k\eta)(1+\eta)^{2k}\le1$ since $(1-n\eta)(1+\eta)^n\le1$
by induction on $n$, and $2k\eta=\eps/8$. The last two inequalities use $\eps\le1$.
The terminal counts satisfy
$(g-1)+\sum_C(|C|-1)=t-1$. Thus there are at most $k-1$ nontrivial
leaves. For a disconnected input treat positive components separately,
keeping isolated terminals. The same leaf bound holds. Each anchor is
an original label, so only the leaf grids add vertices. Each has at most
$A^{kB}$ points, giving the bound $\mathcal U(k,\eps)$ of~\eqref{eq:order}.

\lead{Rational data.}
At each leaf the feasibility tests~\eqref{eq:tests} examine at most
$(1+\lfloor1/\Delta\rfloor)^m$ lower prices. We still enumerate this
larger list. The saving in graph size comes from installing only the
selected maps. Compute $D$ by integer comparisons after clearing
denominators, and compare squared distances to the face points by
rational arithmetic. Ties may be broken arbitrarily.
Minimum cuts determine the scales and the splitting sets.
Each splitting node uses
copies and identifications in graphs of at most the original order.
There are parameter-boundedly many nodes and test vectors. The
feasibility programs~\eqref{eq:tests} have polynomial size in the
input and parameter factors, with solutions of polynomial bit length
by the usual rational linear programming bounds. The transportation
programs per old edge have dimension bounded in the parameters.
Each contribution to an output capacity is a product of a
parameter-bounded number of rational factors. Even a common
denominator formed by multiplying all denominators in a sum has
bit length bounded by their total bit length. Only scalar rescalings
and additions follow the leaf construction. This proves the running-time assertion of
Theorem~\ref{th:approx}.

\subsection{Comparison with the first version}

The growth estimates after Theorem~\ref{th:approx} follow by taking
logarithms in~\eqref{eq:order}, using $p\le k^2/2$, $L\le5k/\sqrt\eps$
and $M\le65k^3/\eps$.

The order bound in~\cite[Section~5]{V1} was
\[
  \mathcal S=k+(k-1)A^{kN},\qquad
  N=(1+\lceil k^2/\eta\rceil)^p,
\]
with the same $A$. Write $q=\lfloor1/\sqrt\eps\rfloor$. We claim
\begin{equation}\label{eq:saving}
              \mathcal U(k,\eps)^{\,q^{p+1}}<\mathcal S .
\end{equation}
Set $K=1+\lfloor4k^2/\eps\rfloor$. Then $pq^2\le p/\eps<K$ and
$qL\le(4k+1)/\eps\le4k^2/\eps<K$. Hence
\[
 Bq^{p+1}=pq^2(qL)^{p-1}<K^p .
\]
Also $2K\le1+\lceil k^2/\eta\rceil$, since $k^2/\eta=4k(4k^2/\eps)$.
As $\mathcal U\le2kA^{kB}\le A^{kB+1}$ and
\[
 (kB+1)q^{p+1}\le2kBq^{p+1}<2kK^p\le k(2K)^p\le kN,
\]
we get $\mathcal U^{q^{p+1}}<A^{kN}\le\mathcal S$.
This compares two explicit upper bounds. It gives no lower bound
on how small a replacement can be.

\section{Precision has a cost even for three pairs}\label{sec:lines}

A large primitive normal can be unstable under a small change of the
region. For the approximation lower bound we instead encode independent
choices in separated bends of a support function. The graph will contain
many paths sharing a common initial segment. A single price assignment
will certify that switching between these paths cannot improve the
support value.

\begin{proposition}\label{prop:packing}
For each integer $M\ge4$ there are simple networks of order $2M+10$,
pathwidth at most eleven and positive integer capacities $O(M^2)$
such that quality $1+1/(8192M^3)$ for three disjoint pairs requires
order $\Omega(\sqrt{M/\log M})$.
\end{proposition}
Here $M$ is a new parameter, independent of~\eqref{eq:order}.

\subsection{The network and two routings}

The pairs, in order, are $LR,ST,UV$. Use a stem
$x_0=L,x_1,\ldots,x_{2M-1}$, two further vertices $Z,R$, and edges
$x_{2i-1}Z$ for $1\le i\le M$ and $ZR$. The $i$th line follows the
stem to $x_{2i-1}$ and exits via $Z$ to $R$. It has odd length
$m_i=2i+1$. Give the stem vertices their index parity, $Z$ even
and $R$ odd. Join each even vertex to hubs $A_1,A_2$ and each odd
vertex to hubs $B_1,B_2$. The four remaining terminals have neighborhoods
\[
 S:\{A_1,A_2\},\quad T:\{B_1,B_2\},\quad
 U:\{A_1,B_1\},\quad V:\{A_2,B_2\}.
\]
Keeping these four terminals, the four hubs, $Z,R$ and two
consecutive stem vertices in each bag gives the pathwidth bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.89cm,y=.76cm,font=\small,
 dot/.style={circle,inner sep=1.7pt,fill=ink},
 hub/.style={circle,draw=teal,fill=teal!6,inner sep=2pt}]
\foreach \i in {0,...,5}{
\node[dot,label=below:{$x_{\i}$}] (x\i) at (\i,0) {};}
\draw[thick,ink] (x0)--(x5);
\node[dot,label=above:{$Z$}] (z) at (3,1.6) {};
\node[dot,label=right:{$R$}] (r) at (5,1.6) {};
\foreach \i in {1,3,5}{\draw[thick,rust] (x\i)--(z);}
\draw[thick,ink] (z)--(r);
\node[above] at (x0) {$L$};
\foreach \i/\x/\y in {A_1/8/2,A_2/8/-.65,B_1/11/2,B_2/11/-.65}{
\node[hub] at (\x,\y) {$\i$};}
\draw[teal] (8,1.66)--(8,-.31) (11,1.66)--(11,-.31)
 (8.38,2)--(10.62,2) (8.38,-.65)--(10.62,-.65);
\foreach \i/\x/\y in {S/8/.675,T/11/.675,U/9.5/2,V/9.5/-.65}{
\node[fill=white,inner sep=2pt] at (\x,\y) {$\i$};}
\end{tikzpicture}
\caption{The lines for $M=3$ and the four hubs. Each even vertex
on the left joins both $A$ hubs and each odd vertex joins both $B$
hubs. The drawing omits those edges. The four letters between hubs
are terminal vertices.}
\end{figure}

Take a positive weight $a_i$ per line. We give two routings on a
line of length $m$ at unit weight. Multiply their loads by $a_i$
and sum over lines to define capacities. Sending an amount through
an edge $eo$ from $S$ to $T$, with $e$ even and $o$ odd, means
splitting equally over the four paths $S,A_j,e,o,B_k,T$.

\lead{Routing P, rates $(1/m,2,1)$.}
Send $1/m$ along the line. Send one $ST$ unit through each of the
two end edges. At each line vertex $x$ of line degree $d_x$, send
$d_x/(2m)$ from $U$ through the first hub of the appropriate parity,
then $x$, then the second such hub to $V$.

\lead{Routing Q, rates $(2,2,0)$.}
Send one $LR$ unit via $A_j,Z$ and one via $x_1,B_j$, each split
equally over $j$. Send $1/m$ of $ST$ through each line edge.
The remaining $ST$ unit goes half via $A_1,U,B_1$ and half via
$A_2,V,B_2$.

\lead{Equal loads.}
The end edges carry $1+1/m$ each and the interior edges $1/m$.
Writing $b_x$ for the number of incident end edges, each link
from $x$ to a hub carries $b_x/2+d_x/(2m)$ in either routing.
The edges incident to $S,T$ carry one each, and those incident to
$U,V$ carry one half each, since the degrees of either parity sum
to $m$. Thus the two routings can be chosen independently on each
line without changing any capacity.

\subsection{A support function with many bends}

Let $h_G(s)$ be the maximum of $s d_1+d_2+d_3$ over routable triples.
We claim that, for $1/2\le s\le2/3$,
\begin{equation}\label{eq:support}
 h_G(s)=\sum_{i=1}^M a_i f_{m_i}(s),\qquad
 f_m(s)=\max\{3+s/m,2+2s\}.
\end{equation}
Choosing P or Q for each term gives the lower bound. For the upper
bound set $w=2s-1$, $h=(1-s)/2$, $p=s/2$. Price each stem edge
and $ZR$ at $w$, and the exit $x_{m-2}Z$ at $w+(s-mw)_+$.
Price links from line vertices to hubs and those incident to $S,T$
at $h$. Price edges incident to $U,V$ at $p$.

Here are three scalar potentials, in each case with absolute increments
bounded by those prices. Paired entries follow the indicated order.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Vertex & $LR$ & $ST$ & $UV$\\
\midrule
even $x_j$ & $\min(jw,1-s)$ & $1-s$ & $1/2$\\
odd $x_j$ & $\min(jw,s)$ & $s$ & $1/2$\\
$Z$ & $1-s$ & $1-s$ & $1/2$\\
$R$ & $s$ & $s$ & $1/2$\\
$A_1,A_2$ & $h$ & $h$ & $p,1-p$\\
$B_1,B_2$ & $s-h$ & $1-h$ & $p,1-p$\\
$S,T$ & $h,s-h$ & $0,1$ & $1/2$\\
$U,V$ & $p$ & $1/2$ & $0,1$\\
\bottomrule
\end{tabular}
\end{center}
In the first column both the moving values and the alternating caps
change by at most $w$ on the stem. At an exit the difference between
$\min((m-2)w,s)$ and $1-s=s-w$ is at most $w+(s-mw)_+$.
Odd values lie in $[w,s]$ with center $s-h$ and radius $h$.
Even values lie in $[0,1-s]$. For the other increments substitute
$h+p=1/2$ and $0\le w\le s$. Hence every route, even one using
several lines, pays at least $s,1,1$ respectively on the three pairs.

Compute total price against the capacities using P. Per unit line
weight the $LR$ path costs $mw+(s-mw)_+$ before multiplying by $1/m$.
Each $ST$ route in P costs $4h+w=1$ and each $UV$ route costs $2p+2h=1$.
The resulting bill is $3+\max(w,s/m)=f_m(s)$, proving~\eqref{eq:support}.

\subsection{Reading the weights and counting replacements}

The breakpoint is $s_m=m/(2m-1)$. Consecutive odd lengths are separated
in $s$ by $2/((2m-1)(2m+3))$. Put $r=1/(64M^2)$.
Each interval $[s_m-r,s_m+r]$ lies in $[1/2,2/3]$ and contains
only its own breakpoint. Every other term is affine there, giving
\begin{equation}\label{eq:readout}
 h_G(s_m-r)-2h_G(s_m)+h_G(s_m+r)
                  = a_i r(2-1/m),\qquad m=m_i .
\end{equation}

Give the $i$th weight the value $m_i/(4M)$ or $5m_i/(4M)$,
allowing the second choice only if $m_i\ge M$. This encodes at least
$M/2$ independent bits, and a bit change changes its weight by at
least one. By~\eqref{eq:readout} distinct inputs differ by at least
$r/4$ at one of the $3M$ test directions. Also
$\sum_i a_i\le5(M+2)/4\le2M$ for $M\ge4$, so all support values
in the interval are bounded by $8M$.

Suppose each input admits a replacement $H$ of order at most $N$
at quality $1+1/(8192M^3)$. At every test,
\[
             0\le h_H(s)-h_G(s)\le\frac1{1024M^2}=r/16.
\]
Pad to $N$ vertices, fix terminal labels and merge parallel edges,
using zero capacities for missing edges. Since quality is at most
two, testing at $1/2$ bounds total feasible rate in $H$ by $32M$.
Cap each edge there at $32M$ without changing feasibility, using
simple paths. Now round each capacity down to a multiple of
$\delta=1/(1024M^2N^2)$. Starting from an optimal path routing for
any test, repair overfull edges in turn by deleting enough path mass
through each. Later deletions cannot increase any load. Total lost
mass is at most $\binom N2\delta\le r/16$, and the objective loss
is no greater. Thus the rounded support differs from $h_G(s)$ by
at most $r/16$ in absolute value, since the two errors have opposite
signs.

The same rounded graph cannot serve two inputs. Counting the possible
capacities gives
\[
             2^{M/2}\le(1+32768 M^3N^2)^{\binom N2}.
\]
If $N<M$, taking logarithms gives the claimed lower bound. For
$N\ge M$ it already holds. Finally multiply all input capacities by
$8M$ to make them integers. Indeed every contribution is an integer
multiple of $m_i/(4M)$ times a multiple of $1/(2m_i)$. The resulting
capacities are $O(M^2)$, and any replacement can be scaled back.
This proves Proposition~\ref{prop:packing}. Taking
$M=\lfloor(8192\eps)^{-1/3}\rfloor$ for sufficiently small $\eps$
proves the lower bound of Theorem~\ref{th:approx}.

\section{What remains open and what was checked}\label{sec:scope}

Theorem~\ref{th:exact} determines the order in $n$ for every fixed
graph of allowed pairs. For approximation there is a large gap even
at six terminals. Can the upper bound be made polynomial in $1/\eps$
for each fixed $k$? For exact planar inputs the construction gives
logarithmic growth. It remains to determine the right order there.

\lead{Verification.}
The proofs in this paper stand on their own. The companion uses Lean
4.34.1 and Mathlib. The list below refers to
\href{https://github.com/joshnunley/flow-sparsifiers/tree/v2.0.0}{v2.0.0}.
The \href{https://github.com/joshnunley/flow-sparsifiers/tree/v1.0.0}{v1.0.0}
sources accompany~\cite{V1}. Both include the original source of Kournif~\cite{Kou}
under its MIT license. In that formulation a commodity is an
antisymmetric edge flow with the prescribed divergence and the sum of
absolute commodity flows is charged to capacity. This agrees with our
path convention. Cancel opposite traversals of each commodity to pass
from paths to edge flows. In the reverse direction decompose positive
directed flows into paths and circulations and discard the latter.
The imported \texttt{AtlasA.Paths.paths\_iff} proves this equivalence.

\begin{itemize}
\item \texttt{ExactThree.linear\_lower} proves that for every budget
$n\ge2010$ there is a six-terminal unit network of order at most $n$
for which agreement on all strictly positive matched triples forces
$n\le20826\,|V(H)|$. It uses a basis of the alignment equations to
limit the number of steps, and a weaker determinant estimate. The
facet and pathwidth assertions use the written proofs.
\item \texttt{FinitePrices.quotient} constructs a bounded exact
quotient given a sufficient finite family of price spaces. Karzanov's
classification supplies that hypothesis in the paper.
\texttt{Tilted.distances} proves the planar price ratios from the
square ties, translation and the indicated path costs for both
orientations. The embedding and path coverage are written arguments.
\item \texttt{FlowGrid.sparsifier} proves the upper bound of
Theorem~\ref{th:approx} for all real capacities. Both all-pairs
inclusions hold for one graph of order at most $\mathcal U(k,\eps)$,
for $k\ge2$ and $0<\eps\le1$. The proof follows
Sections~\ref{sec:transport} and~\ref{sec:scales} through the finite
table of lower prices, the nearest choices at the face points, a
coupling in each block, and joins at single terminals. It differs in
the recursion. It splits the terminals into two parts at a time,
adapting Kournif's scale split, where Lemma~\ref{lem:gap} separates
all groups at once. The intermediate error constants differ as well.
It does not use the earlier theorem selecting representatives of
unspecified size. \texttt{FlowGrid.compare\_order}
proves~\eqref{eq:saving}. Lemma~\ref{lem:gap}, the linear programs and
the running time for rational data use the written proofs.
\item \texttt{SupportCodes.Network.precision} constructs one
integer input on $2M+10$ sites of pathwidth at most eleven and proves
the counting inequality in Section~\ref{sec:lines} against every
replacement at the stated quality. The proof establishes the support
formula after rescaling and obtains the common path table for padded
replacements. \texttt{SupportCodes.Network.small\_error} gives
the lower bound of Theorem~\ref{th:approx} with constant $1/64$
for $0<\eps\le1/524288$, using the natural logarithm.
\item In \texttt{SupportCodes.Allowed}, the results
\texttt{approximate} and \texttt{exact\_size} take a matching of
size three in $F$ and extend the two lower bounds by adding isolated labels.
Lean checks the pathwidth bound for the approximate case.
The exact case uses the written pathwidth argument.
\end{itemize}
The finite examples use exact arithmetic. They illustrate the
constructions and supply no premises to the proofs.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex contributed to the
mathematical results, proofs, manuscript, formalization and verification
programs. Claude (Anthropic) extended Codex's Lean formalization to
the upper bound stated in Theorem~\ref{th:approx} (mainly in 7 of 66
modules, partly adapted from Codex's), working from written proofs by
Codex, which also wrote the remaining modules apart from Kournif's
source. Automated review does not constitute independent human
verification.

\end{document}